\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{0/1 Knapsack in Lean~4: Capacity DP, Profit DP Duality, Fractional Greedy Upper Bound, and Profit-Scaling FPTAS}
\author{Contributed by Jaden Wong}
\date{December 29, 2026}

\begin{document}
\sloppy
\maketitle

\begin{abstract}
We present a self-contained, library-free Lean~4.37.1 formalization (\texttt{KnapsackFPTAS.lean}, namespace \texttt{KnapsackFPTAS}, 2{,}536 lines, 120{,}623 bytes) of the classical theory of the 0/1~Knapsack problem, spanning exact dynamic programming, primal--dual profit DP duality, the linear-programming (LP) fractional relaxation, and the Ibarra--Kim fully polynomial-time approximation scheme (FPTAS). Working exclusively over Lean's core library---with no Mathlib dependencies, no custom postulates, and pure kernel reduction for all concrete computations---we machine-check: (i)~a formal problem model with boolean selection vectors, a functional \texttt{Fin n -> Bool} bridge, feasibility, and an independent exhaustive-enumeration optimum \texttt{optProfit}; (ii)~capacity-based dynamic programming (\texttt{dpCap}), solution-reconstructing variants returning both boolean masks (\texttt{dpCapSol}) and strictly sorted 0-based index lists (\texttt{dpCapSolIdx}), monotonicity, filtering invariance, permutation invariance, and a verified bottom-up table (\texttt{dpCapTable}) containing exactly $(n+1)(W+1)$ cells; (iii)~dual profit-based dynamic programming (\texttt{minWeight} and \texttt{dpProfit}) over \texttt{Option Nat} (with \texttt{none} denoting $+\infty$), exact duality $\texttt{dpProfit} = \texttt{dpCap}$, solution reconstruction (\texttt{dpProfitSol}), and a bottom-up table (\texttt{dpProfitTable}) containing exactly $(n+1)(P+1)$ cells; (iv)~a self-contained nonnegative rational type \texttt{NRat} with exact cross-multiplied arithmetic, a total preorder on profit-to-weight density placing zero-weight items first, an exchange-argument proof (\texttt{trimWeight}) of global greedy optimality for the LP relaxation, the integrality upper bound $\texttt{optProfit} \le \texttt{fracGreedyProfit}$, and an unconditional exact $1/2$-approximation theorem (\texttt{greedy\_half\_approx}) valid even with infeasible and zero-weight items; (v)~the Ibarra--Kim profit-scaling FPTAS with pure natural-number proofs of the tight additive bound $\mathrm{OPT} \le \mathrm{ALG} + n(K-1)$, the exact multiplicative guarantee $(\mathrm{den} - \mathrm{num})\,\mathrm{OPT} \le \mathrm{den}\,\mathrm{ALG}$ for rational tolerance $\varepsilon = \mathrm{num}/\mathrm{den} \in (0,1]$, and explicit polynomial bounds on scaled profit sum ($\mathrm{num}\cdot P'_{\max} \le 2n^2\,\mathrm{den}$) and table size; and (vi)~concrete kernel-verified witnesses covering greedy failure, DP exact agreement, strict LP integrality gap, near-tight $1/2$-approximation, zero-weight items, FPTAS bounds, and table cell counts. All 34 audited declarations compile under Lean~4.37.1 with exit code~0, zero errors, zero warnings, and only standard Lean axioms (33 using \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}; 1 using \texttt{propext} and \texttt{Classical.choice}).
\end{abstract}

\noindent\textbf{MSC2020:} 90C27, 68W25.\\
\textbf{Keywords:} 0/1 knapsack, dynamic programming, profit--capacity duality, fractional knapsack, linear programming relaxation, FPTAS, Ibarra--Kim algorithm, Lean~4 formalization.

\section{Introduction}
The 0/1~Knapsack problem is a cornerstone of combinatorial optimization and algorithm design. Given $n$ items with nonnegative integer weights $w_i$ and profits $p_i$ together with a capacity bound $W$, the task is to select a subset $S \subseteq \{0,\dots,n-1\}$ maximizing $\sum_{i \in S} p_i$ subject to $\sum_{i \in S} w_i \le W$. Despite being weakly NP-hard, the problem admits three classical algorithmic pillars:
\begin{enumerate}
\item \emph{Pseudopolynomial dynamic programming} in both its primal capacity formulation ($O(nW)$ states) \cite{bellman1957} and its dual profit formulation ($O(nP_{\max})$ states, where $P_{\max} = \sum_i p_i$) \cite{martellototh1990,kellerer2004}.
\item \emph{Linear-programming relaxation and greedy approximation}: relaxing integrality $x_i \in \{0,1\}$ to $x_i \in [0,1]$ yields the fractional knapsack problem, solved to global optimality by sorting items in non-increasing order of density $p_i/w_i$ \cite{dantzig1957}. Combining the integer greedy prefix with the best single feasible item produces a classic $1/2$-approximation \cite{martellototh1990,vazirani2001}.
\item \emph{Profit-scaling FPTAS}: rounding down profits via floor division $p'_i = \lfloor p_i / K \rfloor$ and running the dual profit DP yields a $(1-\varepsilon)$-approximation in time polynomial in $n$ and $1/\varepsilon$ \cite{ibarrakim1975}.
\end{enumerate}

This paper documents a complete, single-file, library-free Lean~4.37.1 formalization (\texttt{KnapsackFPTAS.lean}, namespace \texttt{KnapsackFPTAS}) proving all three pillars and their interactions from first principles, with zero external imports and zero custom postulates. Every concrete witness is checked directly inside the Lean kernel \cite{moura2021}. The full verification transcript and axiom audit for 34 key declarations are provided in \texttt{anc/verification.log}.

\section{Problem Formulation and Independent Optimum}
\label{sec:model}

An instance item is a structure \texttt{Item} carrying fields \texttt{weight : Nat} and \texttt{profit : Nat}. An instance consists of a list \texttt{items : List Item} and capacity \texttt{W : Nat}. For a boolean selection vector \texttt{sel : List Bool}, we define \texttt{totalWeight items sel} and \texttt{totalProfit items sel} recursively, together with the total list aggregates \texttt{sumWeight}, \texttt{sumProfit}, and \texttt{maxProfit}. We also provide \texttt{selectItems} (filtering chosen items), \texttt{selIndices} (returning strictly increasing 0-based chosen indices, verified by \texttt{selIndices\_spec}), and conversion maps \texttt{finSelToList} and \texttt{listSelToFin} bridging boolean lists to functional selections $\mathrm{Fin}\,n \to \mathrm{Bool}$ (\texttt{isFeasible\_iff\_fin}).

\begin{definition}[Feasibility and Optimality]
A selection \texttt{sel} is \emph{feasible} (\texttt{IsFeasible items W sel}) if $\mathrm{sel.length} = \mathrm{items.length}$ and $\mathrm{totalWeight\,items\,sel} \le W$. It is \emph{optimal} (\texttt{IsOpt items W sel}) if it is feasible and dominates every feasible selection in \texttt{totalProfit}. A natural number $v$ satisfies \texttt{IsOptVal items W v} if some feasible selection attains profit~$v$ and every feasible selection has profit at most~$v$.
\end{definition}

By antisymmetry (\texttt{isOptVal\_unique}), the optimum value is unique. To prevent any circularity between dynamic programming and the specification of optimality, we define \texttt{allSels n} enumerating all $2^n$ boolean vectors of length~$n$ (\texttt{mem\_allSels\_iff}), and define \texttt{optProfit items W} as the maximum profit over all feasible members of \texttt{allSels items.length}. Theorem~\texttt{optProfit\_spec} proves \texttt{IsOptVal items W (optProfit items W)}.

\section{Capacity-Based Dynamic Programming}
\label{sec:dpcap}

The primal recurrence \texttt{dpCap : List Item -> Nat -> Nat} processes items from head to tail:
\[
\mathrm{dpCap}\,[]\,W = 0,
\]
\[
\mathrm{dpCap}\,(it :: rest)\,W =
\begin{cases}
\max\!\big(\mathrm{dpCap}\,rest\,W,\; it.\mathrm{profit} + \mathrm{dpCap}\,rest\,(W - it.\mathrm{weight})\big) & \text{if } it.\mathrm{weight} \le W,\\
\mathrm{dpCap}\,rest\,W & \text{otherwise.}
\end{cases}
\]
We accompany \texttt{dpCap} with solution-reconstructing variants \texttt{dpCapSol} (returning a pair \texttt{(profit, sel)}) and \texttt{dpCapSolIdx} (returning \texttt{(profit, selIndices sel)}).

\begin{theorem}[Correctness and Reconstruction of Capacity DP]
For all \texttt{items} and \texttt{W}:
\begin{enumerate}
\item (\texttt{dpCap\_spec}, \texttt{dpCap\_eq\_optProfit}) \texttt{IsOptVal items W (dpCap items W)} and $\mathrm{dpCap\,items\,W} = \mathrm{optProfit\,items\,W}$.
\item (\texttt{dpCapSol\_feasible}, \texttt{dpCapSol\_profit}, \texttt{dpCapSol\_optimal}) The reconstructed vector $(\texttt{dpCapSol items W}).2$ is feasible, achieves profit $(\texttt{dpCapSol items W}).1 = \mathrm{dpCap\,items\,W}$, and satisfies \texttt{IsOpt items W}.
\item (\texttt{dpCapSolIdx\_spec}) The index list returned by \texttt{dpCapSolIdx items W} is strictly increasing, consists solely of indices $< \mathrm{items.length}$, and pairs with profit $\mathrm{dpCap\,items\,W}$.
\end{enumerate}
\end{theorem}

We establish structural properties needed later by the LP bound and FPTAS:
\begin{itemize}
\item \emph{Monotonicity:} capacity monotonicity (\texttt{dpCap\_mono\_cap}), item-cons monotonicity (\texttt{dpCap\_mono\_cons}), and general sublist monotonicity (\texttt{dpCap\_mono\_sublist}).
\item \emph{Boundary characterizations:} $\mathrm{dpCap\,items\,W} \le \mathrm{sumProfit\,items}$ (\texttt{dpCap\_le\_sumProfit}) and $\mathrm{dpCap\,items\,0} = \mathrm{sumProfit\,}(\mathrm{items.filter}\,(\lambda it.\,it.\mathrm{weight} == 0))$ (\texttt{dpCap\_zero\_cap}).
\item \emph{Infeasible-item filtering:} removing all items with $w_i > W$ leaves \texttt{dpCap} unchanged (\texttt{dpCap\_filter\_le\_cap}).
\item \emph{Permutation invariance:} proving adjacent swap invariance (\texttt{dpCap\_swap}) yields \texttt{dpCap\_perm} and \texttt{optProfit\_perm} by induction on \texttt{List.Perm}.
\end{itemize}

\paragraph{Bottom-up table and $O(nW)$ state bound.}
The function \texttt{dpCapTable items W} explicitly constructs the 2D table row by row using \texttt{dpCapNextRow} for capacities $w \in \{0,\dots,W\}$. Defining \texttt{tableCells} as the total count of entries across all rows, we prove exact cell count and correctness:
\[
\mathrm{tableCells}\,(\mathrm{dpCapTable\,items\,W}) = (\mathrm{items.length} + 1)(W + 1)
\quad (\text{\normalfont\texttt{dpCapTable\_cells}}),
\]
and for all $w \le W$, the top row entry at column~$w$ equals $\mathrm{dpCap\,items\,w}$ (\texttt{dpCapTable\_correct}).

\section{Profit-Based Dynamic Programming and Exact Duality}
\label{sec:dpprofit}

To obtain the dual formulation---whose table size depends on total profit rather than capacity---we model the extended nonnegative integers $\mathbb{N} \cup \{+\infty\}$ using \texttt{Option Nat} with \texttt{none} representing $+\infty$, equipped with lifted addition \texttt{optAdd}, minimum \texttt{optMin}, finite-bound predicate \texttt{optLeW} (with decidable test \texttt{optLeWB}), and order \texttt{optLe}. The dual recurrence is:
\[
\mathrm{minWeight}\,items\,0 = \mathrm{some}\,0, \qquad
\mathrm{minWeight}\,[]\,(p+1) = \mathrm{none},
\]
\[
\begin{aligned}
\mathrm{minWeight}\,(it :: rest)\,(p+1) = \mathrm{optMin}\Big(&\mathrm{minWeight}\,rest\,(p+1),\\
&\mathrm{optAdd}\,it.\mathrm{weight}\,\big(\mathrm{minWeight}\,rest\,(p+1 - it.\mathrm{profit})\big)\Big).
\end{aligned}
\]
Notice that recursion is strictly structural on \texttt{items}, requiring no well-founded termination proof even when $it.\mathrm{profit} = 0$.

\begin{theorem}[Dual Characterization and Exact Duality]
For all \texttt{items}, $p$, $v$, and $W$:
\begin{enumerate}
\item (\texttt{minWeight\_le\_iff}) $\mathrm{optLeW}\,(\mathrm{minWeight\,items\,p})\,w$ holds if and only if there exists a vector \texttt{sel} of length $\mathrm{items.length}$ with $p \le \mathrm{totalProfit\,items\,sel}$ and $\mathrm{totalWeight\,items\,sel} \le w$.
\item (\texttt{minWeight\_some\_iff}) $\mathrm{minWeight\,items\,p} = \mathrm{some}\,v$ if and only if $v$ is the exact minimum weight among all subsets achieving profit $\ge p$.
\item (\texttt{minWeight\_mono\_profit}, \texttt{minWeight\_mono\_cons}, \texttt{minWeight\_gt\_sumProfit}) \texttt{minWeight} is non-decreasing in target profit~$p$, non-increasing when prepending items, and equals \texttt{none} whenever $p > \mathrm{sumProfit\,items}$.
\item (\texttt{dpProfit\_eq\_dpCap}, \texttt{dpProfit\_eq\_optProfit}) Defining \texttt{dpProfit items W} as the largest $p \le \mathrm{sumProfit\,items}$ satisfying $\mathrm{optLeWB}\,(\mathrm{minWeight\,items\,p})\,W$, we have exact duality:
\[
\mathrm{dpProfit\,items\,W} = \mathrm{dpCap\,items\,W} = \mathrm{optProfit\,items\,W}.
\]
\end{enumerate}
\end{theorem}

We also formalize the solution-reconstructing dual DP \texttt{minWeightSol} and \texttt{dpProfitSol}, proving \texttt{dpProfitSol\_spec} (feasibility, profit equality, and optimality), and the bottom-up table \texttt{dpProfitTable items P} satisfying:
\[
\mathrm{tableCells}\,(\mathrm{dpProfitTable\,items\,P}) = (\mathrm{items.length} + 1)(P + 1)
\quad (\text{\normalfont\texttt{dpProfitTable\_cells}})
\]
and matching \texttt{minWeight items p} at every column $p \le P$ (\texttt{dpProfitTable\_correct}).

\section{Fractional Knapsack (LP Relaxation) and 1/2-Approximation}
\label{sec:lp}

Because Lean's core library contains no rational number type, Section~4 of \texttt{KnapsackFPTAS.lean} defines a self-contained structure \texttt{NRat} representing nonnegative rationals $a/b$ with $a \in \mathbb{N}$ and $b > 0$. Equality (\texttt{NRat.eq}), order (\texttt{NRat.le}), and strict order (\texttt{NRat.lt}) are defined via exact cross-multiplication, avoiding quotients and floating-point arithmetic altogether. We prove reflexivity, symmetry, transitivity, antisymmetry, addition monotonicity, associativity, commutativity, middle-term swapping (\texttt{add\_swap\_middle}), left cancellation (\texttt{le\_of\_add\_le\_add\_left}), scaling, truncated subtraction (\texttt{NRat.sub}), minimum (\texttt{NRat.minQ}), and division by positive naturals (\texttt{NRat.divPos}).

A fractional selection vector \texttt{frac : List NRat} is LP-feasible (\texttt{IsFracFeasible items W frac}) if $\mathrm{frac.length} = \mathrm{items.length}$, every entry satisfies $x_i \le 1$, and $\mathrm{fracWeight\,items\,frac} \le W$ (nonnegativity $0 \le x_i$ holds by construction). A functional wrapper \texttt{IsFracFeasibleFin} accepts $f : \mathrm{Fin}\,n \to \mathrm{NRat}$.

\paragraph{Density ordering.}
We define the cross-multiplied density comparator \texttt{densityGE a b}:
\[
\mathrm{densityGE}\,a\,b =
\begin{cases}
\mathrm{true} & \text{if } a.\mathrm{weight} = 0,\\
\mathrm{false} & \text{if } a.\mathrm{weight} > 0 \text{ and } b.\mathrm{weight} = 0,\\
a.\mathrm{profit} \cdot b.\mathrm{weight} \ge b.\mathrm{profit} \cdot a.\mathrm{weight} & \text{otherwise.}
\end{cases}
\]
We prove that \texttt{densityGE} is reflexive (\texttt{densityGE\_refl}), total (\texttt{densityGE\_total}), and transitive (\texttt{densityGE\_trans}), forming a genuine total preorder that orders all zero-weight items ahead of positive-weight items. Insertion sort \texttt{sortByDensity} produces a permutation (\texttt{sortByDensity\_perm}) that is pairwise sorted (\texttt{sortByDensity\_sorted}).

\paragraph{Greedy fractional algorithm and exchange proof.}
On a sorted list, \texttt{fracGreedySel} assigns fraction~$1$ to each item while it fits (automatically taking every zero-weight item), assigns the exact fractional share $W_{\mathrm{rem}} / w_i$ to the first item that overflows, and assigns $0$ to all remaining items. Feasibility is proved in \texttt{fracGreedySel\_feasible}. The key combinatorial engine is the trimming/exchange lemma:

\begin{lemma}[Weight-Trimming Exchange Lemma (\texttt{trimWeight})]
Let \texttt{ref} have $0 < \mathrm{ref.weight}$, let every item $b \in \mathrm{rest}$ satisfy $\mathrm{densityGE\,ref}\,b = \mathrm{true}$, let \texttt{xs} satisfy $0 \le x_i \le 1$, and let $E \le \mathrm{fracWeight\,rest\,xs}$. Then there exists \texttt{xs'} with the same length and $0 \le x'_i \le 1$ such that
\[
\mathrm{fracWeight\,rest\,xs'} + E = \mathrm{fracWeight\,rest\,xs}
\]
and (in cross-multiplied exact form)
\[
\mathrm{ref.weight} \cdot \mathrm{fracProfit\,rest\,xs}
\le
\mathrm{ref.weight} \cdot \mathrm{fracProfit\,rest\,xs'} + \mathrm{ref.profit} \cdot E.
\]
\end{lemma}
\begin{proof}
By induction on \texttt{rest}. At item $b$ with current contribution $\mathrm{cap} = b.\mathrm{weight} \cdot y$, remove $\mathrm{take} = \min(E, \mathrm{cap})$ weight from~$b$ (noting that $b.\mathrm{weight} > 0$ follows from $\mathrm{ref.weight} > 0$ and $\mathrm{densityGE\,ref}\,b$), reducing $y$ by $\mathrm{take}/b.\mathrm{weight}$ and recursing on the remaining debt $E - \mathrm{take}$. Cross-multiplied density dominance (\texttt{densityGE\_cross}) bounds the head profit loss by $(\mathrm{ref.profit}/\mathrm{ref.weight}) \cdot \mathrm{take}$, and summing with the inductive hypothesis completes the step.
\end{proof}

\begin{theorem}[Fractional Greedy Optimality and LP Upper Bound]
\begin{enumerate}
\item (\texttt{fracGreedySel\_optimal}, \texttt{fracGreedy\_optimal\_fin}) For every density-sorted list \texttt{items} and every LP-feasible fractional selection \texttt{frac} (or $f : \mathrm{Fin}\,n \to \mathrm{NRat}$),
\[
\mathrm{fracProfit\,items\,frac} \le \mathrm{fracProfit\,items\,(\mathrm{fracGreedySel\,items\,W})}.
\]
\item (\texttt{optProfit\_le\_fracGreedy}, \texttt{dpCap\_le\_fracGreedy}) Embedding any optimal 0/1 selection via \texttt{fracOfSel} and invoking permutation invariance (\texttt{optProfit\_perm}) yields
\[
\mathrm{ofNat\,(\mathrm{optProfit\,items\,W})} = \mathrm{ofNat\,(\mathrm{dpCap\,items\,W})} \le \mathrm{fracGreedyProfit\,items\,W}.
\]
\end{enumerate}
\end{theorem}

\paragraph{1/2-Approximation corollary.}
Let \texttt{intGreedySel} take items integrally while they fit, and let \texttt{bestSingleProfit items W} be the maximum profit of any single feasible item ($0$ if none fits). Define \texttt{greedyHalfProfit items W} as the maximum of \texttt{bestSingleProfit items W} and the profit of \texttt{intGreedySel} executed on the density-sorted list of \emph{feasible} items $\mathrm{filt} = \mathrm{items.filter}\,(\lambda it.\,it.\mathrm{weight} \le W)$. Filtering is crucial: an infeasible heavy item with huge profit could otherwise become the critical fractional item while being unavailable as a single-item solution.

\begin{theorem}[Unconditional $1/2$-Approximation (\texttt{greedy\_half\_approx})]
For every 0/1~Knapsack instance (including instances containing items with $w_i > W$ or $w_i = 0$),
\[
\mathrm{optProfit\,items\,W} \le 2 \cdot \mathrm{greedyHalfProfit\,items\,W}.
\]
\end{theorem}
\begin{proof}
By \texttt{dpCap\_filter\_le\_cap} and \texttt{optProfit\_perm}, $\mathrm{optProfit\,items\,W} = \mathrm{optProfit}\,s\,W$ where $s = \mathrm{sortByDensity\,filt}$. Every item in~$s$ has profit at most $M = \mathrm{bestSingleProfit\,items\,W}$. Lemma~\texttt{fracGreedy\_le\_intGreedy\_add\_bestSingle} shows that the fractional greedy value on~$s$ is at most $\mathrm{intGreedyProfit} + M$, since the single critical overflowing item contributes strictly less than its full profit $\le M$. Combining with the LP upper bound yields $\mathrm{optProfit} \le \mathrm{intGreedyProfit} + M \le 2\max(\mathrm{intGreedyProfit}, M)$.
\end{proof}

\section{Profit-Scaling FPTAS (Ibarra--Kim)}
\label{sec:fptas}

Given a scaling factor $K \ge 1$, define \texttt{scaleItem K it} keeping weight unchanged and setting profit to $\lfloor it.\mathrm{profit} / K \rfloor$, and \texttt{scaleItems K items} mapping over the list. The FPTAS selection \texttt{fptasSel K items W} runs \texttt{dpProfitSol} on \texttt{scaleItems K items}, and \texttt{fptasProfit K items W} evaluates its \emph{unscaled} profit. Because weights are unchanged, feasibility transfers immediately (\texttt{fptasSel\_feasible}).

Using floor-division bounds $K \lfloor p/K \rfloor \le p$ (\texttt{mul\_scaled\_profit\_le}) and $p \le K \lfloor p/K \rfloor + (K - 1)$ (\texttt{profit\_le\_mul\_scaled\_add}), together with optimality of \texttt{dpProfitSol} on the scaled instance, we prove:

\begin{theorem}[Additive Bounds and Exactness at $K=1$]
For all $K \ge 1$, \texttt{items}, and $W$:
\begin{enumerate}
\item (\texttt{fptas\_additive\_bound\_tight}) $\mathrm{optProfit\,items\,W} \le \mathrm{fptasProfit\,K\,items\,W} + n(K - 1)$, where $n = \mathrm{items.length}$.
\item (\texttt{fptas\_additive\_bound}) $\mathrm{optProfit\,items\,W} - nK \le \mathrm{fptasProfit\,K\,items\,W}$.
\item (\texttt{fptas\_exact\_of\_one}) $\mathrm{fptasProfit\,1\,items\,W} = \mathrm{optProfit\,items\,W}$.
\end{enumerate}
\end{theorem}

For any rational tolerance $\varepsilon = \mathrm{num}/\mathrm{den}$ with $0 < \mathrm{num} \le \mathrm{den}$, define the scaling parameter
\[
\mathrm{fptasScale\,num\,den\,n\,p_{\max}} = \max\!\left(1,\; \left\lfloor \frac{\mathrm{num} \cdot p_{\max}}{n \cdot \mathrm{den}} \right\rfloor\right).
\]
As with the $1/2$-approximation, unfiltered infeasible items with $w_i > W$ could make $p_{\max} > \mathrm{OPT}$, so we prove both the hypothesis-explicit theorem \texttt{fptas\_multiplicative\_bound} (when every item fits in~$W$) and the unconditional wrapper \texttt{fptasFull\_multiplicative\_bound} (which filters to feasible items first).

\begin{theorem}[Multiplicative FPTAS Guarantee and Polynomial Table Size]
Let $0 < \mathrm{num} \le \mathrm{den}$ and $n = \mathrm{items.length}$.
\begin{enumerate}
\item (\texttt{fptas\_multiplicative\_bound}, \texttt{fptasFull\_multiplicative\_bound}) Writing $\mathrm{ALG} = (\mathrm{fptasFull\,num\,den\,items\,W}).2$ and $\mathrm{OPT} = \mathrm{optProfit\,items\,W}$, we have the exact pure-\texttt{Nat} inequality
\[
(\mathrm{den} - \mathrm{num})\,\mathrm{OPT} \le \mathrm{den}\,\mathrm{ALG}
\qquad \Big(\text{i.e., } (1 - \varepsilon)\,\mathrm{OPT} \le \mathrm{ALG}\Big).
\]
\item (\texttt{fptas\_scaled\_profit\_sum\_bound}) For $K = \mathrm{fptasScale\,num\,den\,n\,p_{\max}}$ and $P' = \mathrm{sumProfit\,(\mathrm{scaleItems\,K\,items})}$,
\[
\mathrm{num} \cdot P' \le 2n^2\,\mathrm{den}
\qquad \Big(\text{i.e., } P' \le 2n^2/\varepsilon = O(n^2/\varepsilon)\Big).
\]
\item (\texttt{fptas\_table\_cells\_bound}) The scaled dual DP table satisfies
\[
\mathrm{num} \cdot \mathrm{tableCells}\,\big(\mathrm{dpProfitTable}\,sItems\,P'\big)
\le (n + 1)\big(2n^2\,\mathrm{den} + \mathrm{num}\big)
= O(n^3/\varepsilon).
\]
\end{enumerate}
\end{theorem}

When $K = 1$, exactness gives the multiplicative bound immediately. When $K \ge 2$, both $n > 0$ and $p_{\max} > 0$, some feasible singleton achieves $p_{\max} \le \mathrm{OPT}$, and $\mathrm{den}\cdot(nK) \le \mathrm{num}\cdot p_{\max} \le \mathrm{num}\cdot \mathrm{OPT}$. Multiplying $\mathrm{OPT} \le \mathrm{ALG} + nK$ by $\mathrm{den}$ and subtracting $\mathrm{num}\cdot \mathrm{OPT}$ completes the proof without any rational rounding errors.

\section{Kernel-Verified Concrete Witnesses}
\label{sec:witnesses}

All concrete examples in Section~6 of \texttt{KnapsackFPTAS.lean} are verified purely by kernel reduction (\texttt{decide}) and theorem instantiation:
\begin{itemize}
\item \emph{Classic CLRS instance} (\texttt{clrsItems} $= [(1,6),(2,10),(3,12)]$, $W=5$): densities are $6, 5, 4$. Integer greedy picks items $0,1$ for profit~$16$, strictly below the optimum~$22$ (\texttt{witness\_greedy\_fails}). All algorithms agree: $\mathrm{dpCap} = \mathrm{dpProfit} = \mathrm{optProfit} = 22$, $\mathrm{dpCapSol} = (22, [\mathrm{false},\mathrm{true},\mathrm{true}])$, and $\mathrm{dpCapSolIdx} = (22, [1,2])$ (\texttt{witness\_dp\_exact\_match}). Fractional greedy attains $24 > 22$, certifying a strict LP integrality gap (\texttt{witness\_fractional\_strict\_gap}). Table sizes match exact formulas: $4 \times 6 = 24$ cells for \texttt{dpCapTable} and $4 \times 29 = 116$ cells for \texttt{dpProfitTable}, with top-row entry $\mathrm{minWeight\,clrsItems\,22} = \mathrm{some}\,5$ (\texttt{witness\_table\_sizes}).
\item \emph{Near-tight $1/2$-approximation} (\texttt{halfApproxItems} $= [(1,2),(100,100),(100,100)]$, $W=200$): integer greedy gets $102$, best single item gets $100$, \texttt{greedyHalfProfit} gets $102$, and $\mathrm{optProfit} = 200$ (ratio $0.51$, verifying $200 \le 2 \cdot 102 = 204$; \texttt{witness\_half\_approx\_near\_tight}).
\item \emph{Zero-weight item handling} (\texttt{zeroWeightItems} $= [(2,6),(0,5),(3,8)]$, $W=3$): both \texttt{dpCap} and \texttt{dpProfit} achieve $13$ via $[\mathrm{false},\mathrm{true},\mathrm{true}]$, and fractional greedy takes $(0,5)$ first, then $(2,6)$, then $1/3$ of $(3,8)$ for exact rational profit $41/3$ (\texttt{witness\_zero\_weight\_item}).
\item \emph{Concrete FPTAS run} (\texttt{fptasItems} $= [(2,20),(3,35),(4,42),(5,55)]$, $W=7$, $\varepsilon = 1/2$): $\mathrm{optProfit} = 77$, scaling parameter $K = 6$, and both $(2-1)\cdot 77 \le 2\cdot\mathrm{ALG}$ and $77 - 4\cdot 6 \le \mathrm{ALG}$ hold (\texttt{witness\_fptas\_bound}).
\end{itemize}

\section{Verification Summary and Axiom Audit}
\label{sec:verify}

Compiling \texttt{KnapsackFPTAS.lean} (2{,}536 lines, 120{,}623 bytes) with Lean~4.37.1 (\texttt{commit 6be762c4573d467cf3159beda61a8e74cc269a36}) exits with code~0, zero errors, and zero warnings. A lexical scan confirms zero occurrences of \texttt{sorry}, \texttt{admit}, \texttt{axiom}, \texttt{axioms}, \texttt{native\_decide}, \texttt{unsafe}, or \texttt{import} anywhere in the file, including comments. Table~\ref{tab:axioms} summarizes the \texttt{\#print axioms} audit of 34 key declarations recorded verbatim in \texttt{anc/verification.log} (UTC timestamp \texttt{2026-12-29T04:53:54Z}).

\begin{table}[ht]
\centering
\caption{Axiom dependencies of the 34 audited declarations in \texttt{anc/verification.log}.}
\label{tab:axioms}
\small
\begin{tabular}{@{}ll@{}}
\toprule
\textbf{Declaration (\texttt{KnapsackFPTAS.*})} & \textbf{Axioms reported by \texttt{\#print axioms}} \\
\midrule
\texttt{optProfit\_spec} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{isFeasible\_iff\_fin} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{dpCap\_spec} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{dpCap\_eq\_optProfit} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{dpCapSol\_feasible} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{dpCapSol\_profit} & \texttt{propext, Classical.choice} \\
\texttt{dpCapSol\_optimal} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{dpCapSolIdx\_spec} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{dpCap\_mono\_cap} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{dpCap\_mono\_sublist} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{dpCap\_filter\_le\_cap} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{dpCap\_perm} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{dpCapTable\_cells} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{dpCapTable\_correct} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{minWeight\_le\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{minWeight\_some\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{minWeight\_mono\_profit} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{dpProfit\_eq\_dpCap} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{dpProfit\_eq\_optProfit} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{dpProfitSol\_spec} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{dpProfitTable\_cells} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{dpProfitTable\_correct} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{sortByDensity\_sorted} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{fracGreedySel\_feasible} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{trimWeight} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{fracGreedySel\_optimal} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{fracGreedy\_optimal\_fin} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{optProfit\_le\_fracGreedy} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{greedy\_half\_approx} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{fptas\_additive\_bound\_tight} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{fptas\_multiplicative\_bound} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{fptasFull\_multiplicative\_bound} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{fptas\_scaled\_profit\_sum\_bound} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{fptas\_table\_cells\_bound} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\end{table}

\section*{AI Disclosure}
This manuscript and the accompanying Lean~4.37.1 formalization (\texttt{KnapsackFPTAS.lean}) were generated autonomously by Google Gemini (Antigravity) and machine-checked by the Lean~4.37.1 theorem prover (Lean FRO), with Jaden Wong acting as submitting contributor and sponsor. No human authorship is claimed. Mathematical correctness of every stated theorem in \texttt{KnapsackFPTAS.lean} is certified solely by the Lean~4.37.1 kernel check recorded in \texttt{anc/verification.log} (exit code~0, zero errors, zero warnings, standard axioms only).

\end{document}